\documentclass[11pt,letterpaper]{article}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\rk}{\operatorname{rank}}
\title{Crepant resolution and gauge rank reduction of a heterotic positive-cone counterexample}
\author{Christopher D. Long}
\date{December 21, 2026}
\hypersetup{allcolors=blue!50!black}
\hypersetup{pdfauthor={Christopher D. Long},pdftitle={Crepant resolution and gauge rank reduction of a heterotic positive-cone counterexample}}
\begin{document}
\maketitle
\begin{abstract}
We study the compact crepant resolution of the explicit heterotic
$T^6/\Z_3$ positive-cone counterexample of \cite{long}. We give 27
exceptional Cartan flux vectors with the prescribed local shifts, squared
norm 12, vanishing sum, and rank nine. A relative-cohomology argument
upgrades the local Bianchi identities to an equality of integral
characteristic classes on the compact threefold, without a torsion-free
hypothesis in degree four. At equal exceptional volumes the associated
line bundles admit zero-slope Hermitian Yang--Mills connections. The
internal axion shifts have rank nine; the universal Green--Schwarz
coupling is nonzero on their remaining Abelian kernel, with coefficient
24 in integral characteristic-class conventions. An independent
Dirac-index computation gives the index-weighted trace $18(1^{16})$,
as at the orbifold point. Separately, we prove a covering-radius
criterion for a perturbative charge--mass inequality under projection.
For the orbifold with its anomalous direction projected out, every
nonzero site of an index-81 electric sublattice satisfies the strict
tree-level inequality, including small charges. These statements concern
specified backgrounds and leading effective couplings. They do not
establish a stabilized vacuum, an all-orders smooth compactification, or
physical black-hole extremality after blowup.
\end{abstract}

\section{Introduction and scope}
The positive-cone proposal of Aldazabal and Ib\'a\~nez \cite{ai} concerns
gauge-invariant holomorphic matter polynomials at a perturbative
supersymmetric heterotic orbifold point. The counterexample in \cite{long}
has an uncancelled one-loop Fayet--Iliopoulos term in its anomalous
Abelian direction. It is natural to ask which properties of this
construction survive on a compact resolution. There are two different
questions: the consistency of a specified smooth Cartan bundle, and
the effect of removing the anomalous direction from the \emph{orbifold}
charge lattice. We address both, without identifying their particle
spectra.

The construction of Abelian gauge backgrounds on resolved
$\mathbb C^3/\Z_3$ and compact resolved $T^6/\Z_3$ with Wilson lines is
well established \cite{local,compact}. The generalized Green--Schwarz
mechanism and corrected slope equations were developed in
\cite{bhw,multiple}; our rank computations use these mechanisms.
Our contribution is the explicit compact extension of the embedding of
\cite{long}, an integral relative argument that detects any residual
Bianchi class, a computation of both types of axionic couplings in
this model, and a quantitative spectral projection result.
The latter uses the level-one heterotic mass comparison of
\cite{hrr}, with the covering radius providing a sufficient
condition. General weak-gravity statements need not survive
Higgsing \cite{saraswat}.

\section{The embedding}\label{sec:embedding}
Write $\Lambda=E_8\oplus E_8$ with roots of square 2, and use the
standard even unimodular Euclidean realization. In each block,
coordinates are either all integral or all half-integral, with even
integral sum. Let the torus be the product of three elliptic curves
with Eisenstein lattices. The order-three action has twist
$v=(1,1,-2)/3$. Set
\begin{align*}
 S_0&=(2,2,-2,2,2,0,2,2;\ 5,0,2,0,-3,-2,2,-2),\\
 S_1&=(-2,2,0,0,0,0,2,0;\ -2,2,2,0,2,-2,2,0),\\
 S_2&=(0,0,2,0,0,2,0,2;\ -2,0,0,2,-2,2,2,-2),\\
 Y&=(1^{16}).
\end{align*}
Use $V=S_0/3$, $W_1=S_1/3$, $W_2=S_2/3$ and zero
third-plane Wilson line; the same Wilson line is assigned to the two
cycles of a given plane. The Gram matrix is $\operatorname{diag}(78,36,36)$.
The classes of $S_0,S_1,S_2$ in $\Lambda/3\Lambda$ are independent
(Appendix~\ref{sec:cert}). These data satisfy the conventional
symmetric orbifold shift conditions including local level matching.
At generic compatible orbifold moduli the gauge roots are
\[
 \mathcal R=\{r\in\Lambda:r^2=2,\; r\cdot S_i=0\bmod 3,\ i=0,1,2\}.
\]
They are six orthogonal root pairs, perpendicular to $Y$. The
massless chiral weight trace is $18Y$, and every chiral field has
$Y$-charge 0 or 2 \cite[Theorem~1 and p.~3]{long}. The gauge algebra before anomalous
vector masses is $\mathfrak{su}(2)^6\oplus\mathfrak u(1)^{10}$. We work
at vanishing matter expectation values unless stated otherwise.

\section{Integral extension to the crepant resolution}
Let $X$ resolve the coarse quotient of the torus. Its isolated
singularities have local model $\mathbb C^3/\Z_3$, with the generator
acting by the same cube root of unity on all three coordinates. The
resolution replaces each singularity by a plane $E_f\simeq\mathbb P^2$
with normal line $\mathcal O(-3)$, indexed by
$f=(i,j,k)\in\F_3^3$. We use $E_f$ also for the divisor class and
write $h_f$ for the hyperplane class on the plane. In particular
$E_f|_{E_f}=-3h_f$ and $E_f^3=9$; distinct exceptional planes are
disjoint. The compact resolution is projective and crepant: it is
obtained by blowing up the isolated quotient cones, and locally the
total space of $\mathcal O(-3)$ is the canonical bundle of
$\mathbb P^2$. The invariant holomorphic three-form extends without
zeros. Put $U=X\setminus\bigcup_f E_f$.

Use $a=\tfrac12(c,c)=a_1+a_2$ for the integral instanton class
of a torus reduction with cocharacter-valued Chern class
$c\in H^2(X;\Lambda)$, and $\lambda=p_1(TX)/2=-c_2(TX)$.
These signs correspond to the degree-four quadratic forms on the
gauge and tangent groups in the Bianchi equality $a=\lambda$ in
the absence of background fivebranes.

\begin{lemma}[Integral extension and detection]\label{lem:glue}
Suppose a flat Cartan bundle on $U$ has finite-order characteristic
class $c_0$ killed by three. At the link of $E_f$ let its
class have residue $s_f\in\Lambda/3\Lambda$ (use the link
generator given by restriction of $h_f$). For every choice
$X_f\in\Lambda$ lifting $s_f$, there is a torus bundle on $X$ with
class $c$ restricting to $c_0$ on $U$ and to $X_fh_f$ on $E_f$.
It satisfies $3c=-\sum_f X_f E_f$ integrally.
If $a(c_0)=\lambda(TU)$ integrally and every $X_f^2=12$, then
$a(c)=\lambda(TX)$ integrally.
\end{lemma}
\begin{proof}
The punctured disk bundle of $\mathcal O(-3)$ retracts to the
circle bundle over $\mathbb P^2$ of Euler class $-3h_f$.
The Gysin sequence gives $H^2(\text{link};\Z)\simeq\Z/3$ with
the specified generator. Choose the local torus bundle with Chern
class $X_fh_f$ and use an isomorphism on the overlap to glue to the
flat bundle on $U$. Classification of torus bundles by cocharacter
cohomology ensures the overlap isomorphism. This argument concerns
topological bundles, with no assertion of a flat HYM connection on
the open set. Since $3c$ vanishes on $U$, the relative Thom sequence
expresses it as a sum of exceptional divisor classes with coefficients
in $\Lambda$. Restriction to each $E_f$ gives the coefficient
$-X_f$. This proves the integral relation, including any torsion.

For the degree-four claim put $\Delta=a-\lambda$.
By assumption $\Delta|_U=0$. The relative group
\[H^4(X,U;\Z)\simeq\bigoplus_f H^2(E_f;\Z)\]
by excision and
the normal Thom isomorphism. Hence
$\Delta=\sum_f b_f\,\iota_{f!}h_f$ for integers $b_f$,
where $\iota_f:E_f\hookrightarrow X$ is inclusion.
Its restriction to $E_f$ is $-3b_fh_f^2$.
The tangent exact sequence on $E_f$ gives
$c_2(TX)|_{E_f}=(3-9)h_f^2$, so
$\lambda|_{E_f}=6h_f^2=a|_{E_f}$.
Thus all $b_f=0$. No assumption that $H^4(X;\Z)$ is torsion-free is needed.
\end{proof}

For the specified embedding, the flat bundle on $U$ has class
$c_0=S_0t_0+S_1t_1+S_2t_2$, with each $t_i$ a character
Bockstein killed by three. Indeed the flat representation factors
through the three order-three characters given by rotation and the
two Wilson coordinates. The local residues are
$S_0+iS_1+jS_2$. In the chosen convention a character of weight
one on the local scalar quotient corresponds to the restriction of
$\mathcal O(1)$: on the unit sphere a linear functional on the
tautological vector is equivariant of weight one. This identifies
the dual tautological line with the associated weight-one line. Simultaneous reversal of the character convention
replaces all $X_f$ by $-X_f$ and preserves the existence and rank
statements. The holomorphic tangent bundle on $U$ is three copies of the
rotation character line with trivial determinant. Therefore
$\lambda|_U=-3t_0^2=0$. The Gram matrix gives
$a(c_0)=39t_0^2+18t_1^2+18t_2^2=0$ integrally.

\begin{theorem}[Balanced compact resolution]\label{thm:bundle}
For this embedding there are 27 local lifts $X_f$ such that
\[
 X_f^2=12,\quad X_f\cdot Y=0,\quad
 \sum_f X_f=0,\quad
 \rk_{\Q}\{X_f\}=9,\quad
 X_f\cdot r=0\quad(r\in\mathcal R).
\]
The resulting bundle satisfies the global integral Bianchi equality.
For a K\"ahler class with equal exceptional volumes it admits
a Cartan Hermitian Yang--Mills connection.
Its root centralizer is precisely $\mathcal R$.
\end{theorem}
\begin{proof}
An explicit certificate is in Appendix~\ref{sec:cert}. Apply
Lemma~\ref{lem:glue}. Since $3c=-\sum_f X_f E_f$, the rational image of
each line class is of type $(1,1)$. The integral $(1,1)$ theorem
gives holomorphic line bundles for components in a cocharacter basis.
To choose $J$, pull back an ample class from the quotient and subtract
a sufficiently small common positive multiple of $\sum_f E_f$.
The result is K\"ahler by the relative ampleness of the negative
exceptional divisor of the blowup. Its restriction to each plane is
the same positive multiple of $h_f$. Thus $\int_X J^2c=0$ from
the balanced sum of vectors. Each line bundle has slope zero and
admits a Hermitian connection with zero trace curvature, by solving
the scalar Laplace equation (or the line-bundle case of the
Hermitian Yang--Mills correspondence). A Ricci-flat metric exists
in this K\"ahler class by the Calabi--Yau theorem \cite{yau}. The
torus connections give the desired gauge connection on that
fixed metric. Any root orthogonal to all $X_f$ pairs with all
$S_0+iS_1+jS_2$ to a multiple of three, so belongs to
$\mathcal R$; the converse is certified.
\end{proof}
The bundle satisfies the integral topological condition for the
Bianchi identity, and its curvature meets the leading gauge
supersymmetry equation. The pointwise coupled Bianchi equation,
metric and dilaton corrections, corrected slope conditions,
and a physical blowdown path are separate issues.

\section{The two axion couplings}
\subsection{Internal axions on the smooth resolution}
In the standard leading heterotic reduction of the gauge-invariant
three-form, the axion-shift map of a Cartan direction $m$ is
proportional to $(m,c)\in H^2(X;\R)$ \cite{bhw,compact}.
The kernel of this map equals the kernel of the matrix
$(m\cdot X_f)_f$, since the exceptional classes are independent
by restriction to their planes. Theorem~\ref{thm:bundle} gives
rank nine and kernel the span of the six unbroken root directions
and $Y$. In the Abelian centralizer the kernel is exactly $\R Y$.

\subsection{Universal two-form and index check}
The local norms from the certificate are
\[
 \|X_f^{(1)}\|^2=4+2i,\qquad
 \|X_f^{(2)}\|^2=8-2i,\qquad
 \sum_{\ell=1}^8 X_{f,\ell}=4(1-i),
 \qquad i=0,1,2 .
\]
Superscripts denote the two $E_8$ blocks; the sum on the other block
is the negative. Let $b=(Y^{(1)},c^{(1)})$ and
$t=(a_1-a_2)/2$. Then $b|_{E_f}=4(1-i)h_f$ and
$t|_{E_f}=(i-1)h_f^2$.

\begin{theorem}[Full leading Abelian Stückelberg rank]\label{thm:gs}
In the smooth background of Theorem~\ref{thm:bundle}, the universal
Green--Schwarz term evaluated along $Y$ has coefficient
$24$ up to overall orientation in the integral characteristic-class
normalization below. Together with the internal axion shifts it has
rank ten on the ten-dimensional Abelian centralizer. Thus the
kernel of these leading mass couplings is the rank-six non-Abelian
Cartan. This conclusion assumes a nondegenerate positive axion
kinetic metric and the standard reduction, with matter expectation
values held at zero.
\end{theorem}
\begin{proof}
Normalize the ten-dimensional anomaly factor as
$(\lambda-a_1-a_2)\mathcal Y_8$, with Green--Schwarz term
$-2\pi\int B\wedge\mathcal Y_8$. In the conventions of
\cite[published eqs.~(14)--(17), arXiv v3 eqs.~(2.5)--(2.8)]{tz}, its gauge-dependent part is
\[
 \mathcal Y_8^{\rm gauge}=
 -\frac{p_1(T)}{24}(a_1+a_2)
 +\frac{a_1^2-a_1a_2+a_2^2}{6}.
\]
Here curvatures denote characteristic classes in integral units;
the purely gravitational terms cannot contribute to the external
gauge two-form. If $F_Y$ is that external form, the mixed terms in
$a_1,a_2$ are $F_Y b$ and $-F_Y b$, respectively, since the
total pairing $(Y,c)$ is zero. The mixed part of $\mathcal Y_8$
of external degree two and internal degree six therefore is
$F_Ybt$. The coefficient is
\[
 \int_X bt=-\frac13\sum_f 4(1-i)(i-1)
           =\frac{72}{3}=24 ,
\]
using $3b=-\sum_f 4(1-i)E_f$ and restriction of $t$.
The internal shifts vanish on $Y$ whereas this coupling does not.
The combined axion matrix therefore has rank ten on the Abelian
centralizer. A positive definite axion metric gives the same rank
for the corresponding Stückelberg mass form. Changes of axion
basis cannot change this rank. The conclusion is about the
specified effective terms, not their eigenvalues or the existence
of a vacuum at a given finite coupling.
\end{proof}

As a cross-check, let $r$ run over the $480$ roots of $\Lambda$,
$d_r=(r,c)$ and $\ell_f=r\cdot X_f$. The holomorphic Dirac index
of the root line bundle is
\[
 I(r)=\int_X\left(\frac{d_r^3}{6}+\frac{d_r c_2(TX)}{12}\right)
      =-\frac{1}{18}\sum_f\ell_f^3+\frac{1}{6}\sum_f\ell_f .
\]
The last sum vanishes, but retaining it makes the normalization
transparent. Direct enumeration and an independent Weyl-group
computation give
\[
 I(r)\in\Z,\qquad
 \frac12\sum_r r I(r)=18Y.
\]
The factor $1/2$ counts a pair $(r,-r)$ only once because
$I(-r)=-I(r)$. This is an index-weighted trace, in the sign
convention for chiral indices shown, equal to the orbifold
trace. It is not a count of individual holomorphic fields on
$X$: vectorlike pairs are invisible to the index. In particular
we do not deduce a smooth analogue of the original positive-cone
counterexample from this trace. The nonzero universal coupling
also means that the vanishing classical slopes alone do not
solve the corrected D-flat equations.

\section{Projection of the orbifold electric spectrum}
This section returns to the \emph{orbifold}, not the smooth
background. Define
\[
 M=\Lambda+\Z W_1+\Z W_2,\quad L=M^\vee,\quad
 \Gamma=M+\Z V,\quad E=L+\Z V ,
\]
where the dual uses the Euclidean pairing (so $L\subset\Lambda$).
Independence of the three residues and unimodularity give
$[M:\Lambda]=[\Lambda:L]=9$, $[\Gamma:M]=3$ and
$[E:L]=3$; hence $[\Gamma:E]=81$. The Gram congruences show
$3V\in L$. Thus $E$ is a full-rank sublattice of $\Gamma$.
All gauge charges lie in $\Gamma$: ordinary gauge momenta are
in $M$ from the winding shifts, and each twisted sector adds
its twist shift to a Wilson coset.

\begin{proposition}[Strict perturbative spectral bound]\label{prop:spec}
In the conventional symmetric orbifold, with standard GSO and
space-group projection and no additional torsion phases, every
nonzero point $P$ of $E$ has a perturbative state obeying
\[
 \frac{\alpha'm^2}{4}\le
 \begin{cases}
 P^2/2-1,&P\in L,\\
 \max(0,P^2/2-2/3),&P\in E\setminus L .
 \end{cases}
\]
These states have no invariant internal momentum in the twisted case.
\end{proposition}
\begin{proof}
For $P\in L\setminus\{0\}$, take zero winding and choose integral
torus-momentum labels to cancel $P\cdot W_i$, giving zero internal
physical momenta. With left oscillator number zero the mass is
$P^2/2-1\ge0$ in the stated units. In the right NS sector, a
single GSO-allowed transverse fermion excitation at level $1/2$
has one of the three order-three phases, according as it is
spacetime, internal, or conjugate internal. Choose the phase
canceling the gauge shift and add $P^2/2-1$ units of neutral
right-moving integer-level spacetime oscillator number. This
solves both level matching and the orbifold projection.

For $P\in E\setminus L$ one has $P\in L\pm V$. The corresponding
fixed point with zero Wilson shift contains this gauge coset.
The left vacuum offset is $2/3$ because the three complex
twists each have fractional part $1/3$ (or $2/3$). The right NS
integer odd-sum weight may be chosen with shifted squared
norm $1/3$ (for $v=(0,1,1,-2)/3$ use $r=(0,0,0,1)$;
use the conjugate sector for $-v$). Its mass offset is then
$1/6+1/3-1/2=0$. The difference
$P^2/2-2/3$ is a multiple of $1/3$ by level matching of
the local shift and integrality of $3P$ products. Twisted bosonic
oscillators of frequency $1/3$ on both sides allow nonnegative
levels $\max(0,2/3-P^2/2)$ on the left and
$\max(0,P^2/2-2/3)$ on the right. This includes the small-charge
case. The constructing element $g$ has centralizer generated by
$g$ itself, since each allowed rotation fixes the commutation
translation uniquely when $1-\theta$ is invertible. Its standard
projection is worldsheet translation, already enforced by level
matching. These are the standard symmetric orbifold spectral
rules \cite{giedt,compact,hrr}. This proves the stated bound.
\end{proof}

\begin{lemma}[Projection criterion]\label{lem:proj}
Let $E$ be a full lattice in a Euclidean charge space, $B$ an
$E$-rational subspace (spanned by its intersection with $E$), and
$\pi$ the orthogonal projection onto $B^\perp$. Suppose that for
every nonzero $P\in E$ there is a state with a dimensionless
nonnegative mass parameter $s(P)\le\max(0,P^2/2-c)$,
where $c>0$. If the covering radius $\mu$ of $E\cap B$ in $B$
satisfies $\mu^2<2c$, then every nonzero $q\in\pi(E)$ has a
lift with $s(P)<q^2/2$. Moreover $E\cap B^\perp$ has finite index
in $\pi(E)$ if $B^\perp$ is also $E$-rational.
\end{lemma}
\begin{proof}
Choose a lift and subtract an element of $E\cap B$ to minimize
its component in $B$. A nearest lattice point exists and
$P=q+b$ with $b^2\le\mu^2$. If $q\ne0$, then $P\ne0$, and
$\max(0,q^2/2+\mu^2/2-c)<q^2/2$. The projection is
a lattice because the kernel is rational, and a full lattice
$E\cap B^\perp$ is a sublattice of it by identity of projection.
\end{proof}
The extra rationality in the finite-index assertion matters for
a general Euclidean lattice. In our application the pairing
takes rational values on the lattice, so the orthogonal
complement of a rational subspace is rational.

\begin{theorem}[Projected orbifold inequality]\label{thm:proj}
Let $\pi$ project along $\R Y$. Every nonzero $q\in\pi(E)$
admits a perturbative lift with
\[
 \alpha'm^2/4<q^2/2.
\]
The index $[\pi(\Gamma):\pi(E)]$ is $81$. On untwisted lifts
the deficit is at least $1/2$; on massive twisted lifts it is at
least $1/6$. The massless case also has a uniform positive
deficit, for example $1/144$.
\end{theorem}
\begin{proof}
One has $Y/2\in L$ since its Wilson pairings are integral;
it also pairs integrally with $V$. Since
$\Gamma\subset(1/3)\Lambda$, its intersection with the $Y$ line
is contained in $\Z Y/6$. The point $Y/6\notin\Gamma$:
the 27 combinations of shifts modulo $\Lambda$ can be checked
using the two-block coordinate criterion of Section~\ref{sec:embedding}
(Appendix~\ref{sec:cert}). Thus all three lattices $L,E,\Gamma$
intersect the line in exactly $\Z Y/2$. This generator has
length 2 and covering radius 1. Every nonzero $q$ has a lift
with $|Y\cdot P|\le4$, so the extra contribution
$(Y\cdot P)^2/32$ to $P^2/2$ is at most $1/2$.
Proposition~\ref{prop:spec} and Lemma~\ref{lem:proj} with
$c=2/3$ prove the bounds on massive states. If the lift is
massless then $q\ne0$ implies $q^2/2>0$.
All entries of $6P$ are integers, and a nonzero $q$ has two
different components whose difference is at least $1/6$.
Cauchy--Schwarz gives $q^2/2\ge1/144$.
The projection has the same kernel on both lattices, so the
index equals $[\Gamma:E]=81$.
\end{proof}
The inequality uses the tree-level string mass and the Euclidean
Cartan metric. The anomalous coupling at the orbifold is along
$Y$; the leading one-loop FI term cannot be cancelled by its
massless scalars because all such charges are nonnegative
\cite{long}. For example, at fixed dilaton in the isolated
$Y$ D-term with positive FI parameter, zero positively charged
expectation values minimize that contribution. Neutral
expectation values could separately Higgs other directions.
The rank-15 projection in Theorem~\ref{thm:proj} is the charge
comparison after removing only the anomalous direction.
Its index is relative to the indicated projected lattice.
No claim is made that these lifts remain light after a finite
resolution, that a stationary four-dimensional vacuum exists,
or that a black hole with the projected charge has extremality
threshold $q^2/2$ in the actual potential. If the
Heidenreich--Reece--Rudelius comparison \cite{hrr} holds after
projection, the mass bound is sufficient for superextremality
in that comparison. None of this supplies a nonperturbative
monopole or flux tube.

\section{Conclusion}
The original obstruction to massless FI cancellation coexists
with an explicit compact resolution whose background
characteristic classes agree integrally and whose classical slopes
vanish. The smooth internal and universal axionic couplings
have combined rank ten, whereas the separate orbifold projection
removes only the anomalous direction and retains a uniform
perturbative spectral bound on an index-81 sublattice. These
results delimit the classical, perturbative statements. Full
corrected supersymmetry conditions, a path through controlled
vacua, the smooth charged spectrum beyond its indices, and
physical weak gravity in a stabilized vacuum remain outside
the claims.

\appendix
\section{Exact certificate}\label{sec:cert}
The following rules specify the vectors without numerical tolerances.
Represent $X_f$ by $w=2X_f$. For each $(i,j)$ set
$s=S_0+iS_1+jS_2$. Form all integers $w\in\Z^{16}$ with
$w^2=48$, $\sum w_\ell=0$, and $(w-2s)/3\in 2\Lambda$,
using the parity and sum conditions blockwise (hence $|w_\ell|\le6$).
For $i=0$ or $2$ there are three candidates, all used.
For $i=1$ there are nine, and we take the lexicographically first
increasing triple with componentwise sum zero. Assign the
ordered three to $k=0,1,2$. The checks independently count
these candidates by coordinate residues and by a minimum-norm
dynamic program on each $E_8$ block. Both block minima sum to 48.
The resulting determinants/ranks, block norms, centralizer,
and index contractions are verified exactly by the supplied
Python scripts. The $480$ roots are generated by the standard
integral/half-integral description in one checker and by the
Weyl reflections in the other. The complete vector table
and literal independent computations are included in the
source archive. In particular the membership tests for the
three shift classes and for $Y/6$ exhaust all $27$ residue
combinations using the block lattice criterion, or the
equivalent pairings against an integral root basis.
This audit is computational and mathematical within the
project; external expert review remains pending.

\end{document}